\documentclass[11pt,a4paper,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amssymb,mathtools,enumitem,etoolbox}
\usepackage[expansion=false]{microtype}
\makeatletter
\patchcmd{\@setauthors}{\MakeUppercase{\authors}}{\normalsize\authors}{}{}
\def\@setdate{\@date\@addpunct.}
\makeatother
\usepackage[margin=29mm,top=29mm,bottom=29mm,headsep=7mm,headheight=14pt]{geometry}
\usepackage{xcolor}
\definecolor{bibliolink}{RGB}{26,56,94}
\usepackage[unicode,colorlinks,linkcolor=black,citecolor=black,urlcolor=bibliolink,bookmarksnumbered]{hyperref}
\hypersetup{pdftitle={On the Existence of Countable Universal Graphs},
 pdfauthor={Adam Henriksson},
 pdfsubject={Strong universality for classes of graphs defined by forbidden subgraphs},
 pdfkeywords={universal graphs, forbidden subgraphs, finite diagrams, Lean 4}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{thma}{Theorem}

\newtheorem*{corollary}{Corollary}
\newcommand{\N}{\mathbb N}
\newcommand{\K}{\mathcal K}
\newcommand{\CC}{\mathcal C}
\newcommand{\T}{\mathcal T}
\newcommand{\MM}{\mathcal M}
\newcommand{\conf}{\mathrel{\perp}}
\newcommand{\emp}{\varnothing}
\newcommand{\prof}{\operatorname{prof}}
\newcommand{\lc}[1]{{\small\ttfamily #1}}
\newcommand{\lead}[1]{\par\smallskip\noindent\textbf{#1.}\enspace}
\newcommand{\gucommit}{f12e980c1fd85628549db6f8c2ff60e0f7a36424}
\newcommand{\gurepo}{https://github.com/fireflySentinel-experiments/wp-open-math-problem-llm-experiment}
\setlist{topsep=3pt,partopsep=0pt,itemsep=2pt,parsep=0pt}
\begin{document}
\title{On the Existence of Countable Universal Graphs}
\author{Adam Henriksson}
\date{\textit{First draft} 11 December 2026. \textit{Revised} 12 and 18 December 2026.}

\begin{abstract}
Let $\CC$ be a finite set of finite graphs. We give a criterion for the existence of a countable $\CC$-free graph containing every countable $\CC$-free graph as an induced subgraph. We also determine the least size of a universal family. Two finite $\CC$-free graphs are incompatible if no $\CC$-free graph contains both as induced subgraphs. If a countable family suffices, its minimum size is the supremum of the sizes of finite families of pairwise incompatible graphs. Otherwise $2^{\aleph_0}$ graphs are needed. The latter case occurs precisely when the finite extensions of some fixed labelled graph contain an infinite binary tree in which the two successors at each node are incompatible over the labels. Using Gu's reduction, we show that deciding whether one graph suffices is $\Pi^1_1$-complete even when each forbidden graph is connected, has radius at most three and contains a clique of a prescribed order.
We present a computer-assisted proof, verified in Lean~4. The results have not been independently reviewed.
\end{abstract}
\maketitle
\markboth{ON THE EXISTENCE OF COUNTABLE UNIVERSAL GRAPHS}{ON THE EXISTENCE OF COUNTABLE UNIVERSAL GRAPHS}

\section{Introduction}\label{intro}
Given a set $\CC$ of graphs, call a graph $\CC$-free if it contains no member of $\CC$ as a subgraph. When does there exist a countable $\CC$-free graph which contains every countable $\CC$-free graph as an induced subgraph? Such a graph is called \emph{strongly universal}, or simply \emph{universal} in this paper. Extra edges are allowed in a copy of a forbidden graph, whereas an embedding into the universal graph must preserve both edges and nonedges.

Consider $\CC=\{2K_2\}$. Any two edges of a $\CC$-free graph must meet. If $ab$ and $ac$ are two such edges, the only possible edge not incident with $a$ is $bc$. If $bc$ is present, every edge lies on the triangle $abc$. Thus the nonisolated vertices, if any, induce a star or a triangle. An infinite star and a triangle, each with countably many isolated vertices, suffice to accommodate all the graphs in the class. No single graph suffices, since the triangle and the three-leaf star cannot occur together \cite[Example~5.4]{gu}.

Let $\K$ be the class of countable $\CC$-free graphs. A family of members of $\K$ is \emph{universal} if each graph in $\K$ embeds in some member of the family. We call the members of the family \emph{hosts} and denote the least size of a universal family by $u(\K)$. In the preceding example $u(\K)=2$. Komj\'ath and Pach \cite{kp} proved that for countable graphs without two vertex-disjoint cycles a countable family suffices and no finite family does.

Two graphs in $\K$ are \emph{incompatible} if no member of $\K$ contains both as induced subgraphs. Any $k$ pairwise incompatible finite members give the lower bound $u(\K)\ge k$. For a finite set of finite forbidden graphs these bounds determine $u(\K)$ whenever a countable family suffices.

Cherlin, Shelah and Shi \cite[Theorem~2]{css} showed that when the forbidden graphs are also connected, a universal graph exists if and only if the model companion of the theory of $\CC$-free graphs has only countably many $n$-types for each $n$. They also asked whether the existence of a universal graph can be decided effectively. Cherlin and Shelah \cite[p.~4, Problem~1]{block} state the decision problem for strong universality explicitly. Gu \cite[Theorems~1.2 and~1.3]{gu} proved that it is $\Pi^1_1$-complete by a reduction from well-founded trees.

Our criterion for $u(\K)=1$ uses finite graphs with a common labelled subgraph. Gu \cite[Theorem~1.4]{gu} gives an independent construction of the same criterion using rooted ages. We also construct a universal family of minimum size.

\subsection{Finite diagrams}\label{diagrams}
All graphs are simple. We include finite graphs among the countable ones and put $\N=\{0,1,\ldots\}$. We write $[0,n)$ for the first $n$ natural numbers. An ordinary copy is given by an injection preserving edges. Unless otherwise specified, an embedding is induced. Until Section~\ref{infinite} we represent $\CC$ by a finite list of finite graphs. Repetitions have no effect. If the graph on no vertices is forbidden, $\K$ is empty, $u(\K)=0$ and there is no universal graph. Except where indicated we exclude this case.

Let $A$ be a finite member of $\K$ with an ordering of its vertices. We call $A$ the \emph{base}. A \emph{diagram over $A$} is a finite member of $\K$ with a distinguished induced copy of $A$, its vertices labelled in the given order. Let $P_A$ be the set of these diagrams up to isomorphism preserving the labels. We write $B\le D$ if $B$ embeds in $D$ over $A$, that is, with corresponding labels identified. Write $B\conf D$ if $B$ and $D$ are \emph{incompatible}, meaning that they have no common upper bound in $P_A$. For $A=\emp$ we recover the incompatibility of unlabelled graphs in the introduction.

To decide whether $B\conf D$ we need only consider graphs on at most
\[
                      |B|+|D|-|A|
\]
vertices. Indeed, we can restrict a common extension to the union of the two images. Try all identifications of vertices of $B$ with vertices of $D$ that match the labels and are injective on each side. In each case keep the edges required by the two copies and check that both copies are induced and the union is $\CC$-free. Deleting edges not required by either copy cannot create a forbidden subgraph.

\begin{theorem}\label{t1}
Assume that the graph on no vertices is allowed. Then $\K$ has a universal member if and only if the following two conditions hold.
\begin{enumerate}[label=(\roman*),nosep,leftmargin=2em]
\item Any two finite members of $\K$ embed in a common member of $\K$.
\item There is no finite $A\in\K$ for which $P_A$ contains diagrams $B_s$, $s\in 2^{<\N}$, satisfying
\[
        B_s\le B_{s0},B_{s1}\quad\text{and}\quad B_{s0}\conf B_{s1}
        \quad\text{for every }s.                                    \tag{1}\label{split}
\]
\end{enumerate}
\end{theorem}

Here $2^{<\N}$ is the set of finite binary strings. We refer to a family satisfying \eqref{split} as a \emph{splitting tree}. When the forbidden graphs are connected, (i) follows by taking disjoint unions. The same labels are used throughout the tree in (ii). We allow the empty base, for which (i) already rules out a split.

Sections~\ref{obstructions} and~\ref{profiles} prove Theorem~\ref{t1} and construct a minimum universal family. In Section~\ref{selectors} we ask whether the embeddings can be chosen continuously, and in Section~\ref{forests} we compute $u(\K)$ when a linear forest is forbidden. After some examples, Section~\ref{packing} gives the formula for $u(\K)$ in terms of incompatible finite graphs. Sections~\ref{decision} and~\ref{diversity} deal with the decision problem. In Section~\ref{infinite} we allow infinite forbidden graphs.

\section{The obstructions to universality}\label{obstructions}
\subsection{How many hosts a splitting tree requires}
If (i) fails, the incompatible pair rules out a universal graph. Suppose now that there is a splitting tree as in \eqref{split}. For each infinite binary sequence take the union of the diagrams along its branch, renaming vertices so that the embeddings become inclusions. The union belongs to $\K$, since a copy of a finite forbidden graph would occur at a finite stage.

Fix a host $U$ and a tuple $\bar u$ of images of the vertices of $A$ in $U$. The union along at most one branch can embed in $U$ with image tuple $\bar u$. Otherwise, at the first place at which the two sequences differ, the two incompatible diagrams would embed over the same tuple. A countable host has only countably many such tuples. Hence
\[
                  u(\K)=2^{\aleph_0}.                               \tag{2}\label{continuum}
\]

Indeed, for a universal family indexed by $J$ we get an injection of $2^\N$ into $J\times\N$ by choosing an embedding for each branch and recording the host and the image tuple. In particular, $J$ is uncountable. To see directly that $|J\times\N|=|J|$, take a maximal disjoint family of countably infinite subsets of $J$. The remainder is at most countable and can be added to one member of the family. Pairing natural numbers within each part gives the required injection of $J\times\N$ into $J$. The reverse bound follows since there are at most $2^{\aleph_0}$ countable graphs up to isomorphism.

\subsection{A computable order}\label{order}
We can express both conditions of Theorem~\ref{t1} by the well-foundedness of one computable tree, as in \cite[Corollary~5.5]{gu}. In the following construction we need only the lists of diagrams at successive levels. The parent of each diagram need not be specified.

A \emph{frontier} is a finite list of finite graphs with ordered lists of labels. Allow a move from a nonempty frontier $X$ to a frontier $Y$ if each entry of $X$ has two incompatible extensions among the entries of $Y$. The parent and its two extensions must be diagrams over the same ordered base, with distinct labelled vertices. Repetitions and shared witnesses are permitted. The levels of a splitting tree \eqref{split} give successive frontiers. Conversely, choose an entry on the first frontier of any infinite run. Choose its two witnesses in the second frontier, their witnesses in the third, and so on. This gives \eqref{split} over the base of the first entry.

Let $\T$ be the tree of finite sequences, including the empty sequence, in which consecutive symbols obey the move rule. Besides frontiers, allow two other kinds of symbol. An unlabelled pair may repeat if both graphs belong to $\K$ and are incompatible. A special symbol may repeat if the empty graph is forbidden. There are no other transitions. Any symbol can occur first, but an invalid record has no successor.

Use a fixed effective coding of the symbols by natural numbers, with computable decoding. Order the nodes of $\T$ by putting a proper extension before its initial segment and otherwise comparing the first unequal codes, the smaller one first. This is the Kleene--Brouwer order \cite{sacks}. An infinite branch gives an infinite descending sequence. Conversely, in an infinite descending sequence, discard the empty sequence if it occurs. The first codes are nonincreasing, so they are eventually constant. On this tail omit the common first symbol and repeat the argument. The successive symbols give an infinite branch.

Thus the order is a well-order if and only if the empty graph is allowed and conditions (i) and (ii) hold. Once we prove sufficiency in Theorem~\ref{t1}, this will give a well-order criterion for universality. Since the finite checks are uniform in $\CC$, it will also give the $\Pi^1_1$ upper bound in Section~\ref{decision}.

\subsection{Countably infinite graphs}\label{infonly}
Some formulations require both the host and the graphs to be embedded to be countably infinite. If a forbidden graph is edgeless, no infinite graph is allowed. Otherwise delete all isolated vertices from each forbidden graph, as in Gu \cite[Proposition~7.3(i)]{gu}. In an infinite graph any copy of the remaining part extends to a copy of the original by choosing finitely many unused vertices. Conversely, adding isolated vertices to a graph allowed by the shortened list cannot create a copy of a graph on that list. A universal graph for the shortened list therefore gives one for the original infinite inputs after adjoining countably many isolated vertices. In the other direction, a universal graph for the original infinite inputs contains every graph allowed by the shortened list, since we can first add isolated vertices to the graph to be embedded.

\section{Maximal profiles and the construction of the hosts}\label{profiles}
\subsection{Profiles of tuples}

For a graph $G\in\K$ with a finite ordered tuple $\bar a$ of distinct vertices inducing $A$, write $\prof(G,\bar a)$ for the set of diagrams in $P_A$ embedding over $\bar a$. In the terminology of \cite[Section~5]{gu} this is the rooted age of $(G,\bar a)$. We call this set the \emph{profile} of $\bar a$ in $G$. It is an \emph{ideal}, that is, a nonempty downward closed set in which any two diagrams have a common upper bound in the set. Indeed, take the union of their finite images. Conversely, enumerate an ideal and choose successive upper bounds in it to obtain a cofinal chain. After renaming vertices to make the embeddings inclusions, its union realizes exactly the ideal, since every finite image occurs at a finite stage.

For connected constraints the countability of types in \cite[Theorem~2]{css} corresponds to the countability of maximal profiles below. The description of the existentially closed graphs in \cite[Theorem~1]{css} also applies to disconnected constraints. As the authors explain in the remark following that theorem, joint embedding gives completeness of the theory. To count the hosts we will need a construction that also works when joint embedding fails.

We use the following compactness argument \cite[Lemma~5.1]{gu}. Two labelled graphs in $\K$ have a joint extension over their labels if each pair of finite induced subgraphs containing the labels does. Here and below a joint extension must belong to $\K$. Exhaust both graphs by finite pieces and choose a joint extension at each stage. Give every vertex a name. At each stage record which of the names then present have equal images and which have adjacent images. This gives countably many questions, each with two possible answers. Repeatedly pass to an infinite subsequence on which the answer to the next question is constant, and take a diagonal subsequence. Each answer is then eventually constant.

The limiting equalities define an equivalence relation, and adjacency is well defined on its classes. Any failure of these statements would use only finitely many answers and persist at late stages. The same argument gives induced embeddings on both sides, agreement on the labels and avoidance of each forbidden graph. Choosing a representative of each class gives a countable joint extension. For countably many graphs assume that every finite collection of finite pieces can be joined over the labels. At stage $n$ use pieces from the first $n$ graphs. The same proof applies.

\subsection{Maximal profiles}
Every ideal extends to a maximal one. Start with a realization and consider all finite diagrams over its tuple in turn. If the current graph and the diagram being considered have a joint extension over the tuple, pass to such an extension. Preserve old vertices by renaming. The union is allowed. Any diagram passed over at an earlier stage is still impossible to adjoin, since a joint extension of the union would also extend the graph at that stage.

\begin{lemma}\label{t2}
An ideal $I$ of $P_A$ is maximal if and only if each $B\in P_A\setminus I$ is incompatible with some $D\in I$.
\end{lemma}

\begin{proof}
If the stated condition holds, directedness rules out any larger ideal. Conversely, realize a maximal $I$ by $(G,\bar a)$. If $B$ is compatible with every member of $I$, the compactness argument joins $B$ to $G$. The resulting profile contains $I$ and $B$, so $B\in I$. The same argument proves maximality of the profile of the union in the preceding construction.
\end{proof}

\subsection{Counting the maximal profiles}\label{count}
Write $\MM_A$ for the set of maximal ideals of $P_A$. We show that if $\MM_A$ is uncountable, there is a splitting tree over $A$. The argument is an adaptation of Gu's splitting lemma \cite[Lemma~5.3]{gu}.

For $d\in P_A$ put $X_d=\{I\in\MM_A:d\in I\}$. Suppose $\MM_A$ is uncountable. Some $X_d$ is uncountable since $P_A$ is countable. Remove from $\MM_A$ the union of all the countable $X_b$. This removes only countably many ideals.

If $X_d$ is uncountable, choose two distinct ideals $I,J\in X_d$ that were not removed. By maximality we can take $a\in I\setminus J$. Lemma~\ref{t2} gives $b\in J$ with $a\conf b$. Choose a common extension $e$ of $d,a$ in $I$ and a common extension $f$ of $d,b$ in $J$. Then $e\conf f$, and both $X_e$ and $X_f$ are uncountable because they contain remaining ideals. Repeating the construction gives \eqref{split}. Thus (ii) implies that $\MM_A$ is countable for each $A$. Since there are only countably many ordered finite bases up to isomorphism, the same holds over all bases together.

\subsection{Recovering the maximal profiles from the order}
There is also a way to list the maximal profiles by transfinite recursion. Suppose (ii) holds. Start with $D^0=P_A$ and set
\[
 D^{\alpha+1}=\{d:\exists e,f\in D^\alpha\
                    (d\le e,\ d\le f,\ e\conf f)\}.                 \tag{3}\label{derivative}
\]
At a limit ordinal take the intersection of earlier sets. The sets are downward closed and decreasing. A nonempty fixed point gives \eqref{split} by successive choices. Since there are only countably many entries, the process empties at a countable stage. Write $\rho(d)$ for the ordinal with $d\in D^{\rho(d)}\setminus D^{\rho(d)+1}$. Extension cannot increase rank.

\begin{lemma}\label{t3}
For each $d\in P_A$ put
\[
 I_d=\{a:\exists e\;(d\le e,\ a\le e,\ \rho(e)=\rho(d))\}.            \tag{4}\label{rankrow}
\]
Then $\MM_A$ consists of the distinct sets $I_d$ which are ideals and satisfy the condition of Lemma~\ref{t2}.
\end{lemma}

\begin{proof}
Choose $d$ of least rank in a maximal ideal $I$. Every extension of $d$ in $I$ has that rank, so directedness gives $I\subseteq I_d$. If $a\in I_d\setminus I$, take $b\in I$ incompatible with $a$. Choose a common extension $f$ of $d,b$ in $I$ and a witness $e$ for $a$ in \eqref{rankrow}. Since $a\conf b$, we have $e\conf f$. Both extend $d$ and have rank $\rho(d)$, so \eqref{derivative} gives $d\in D^{\rho(d)+1}$, a contradiction.
\end{proof}

To bound all the ranks at once, restrict $\T$ to sequences of frontiers. If all entries of a nonempty last frontier lie in $D^\alpha$ in the corresponding sets $P_A$, the node has tree rank at least $\alpha$. Induct on $\alpha$, extending all entries at once at a successor. The Kleene--Brouwer order on these finite sequences therefore bounds all deletion ranks. We can use this order to index the stages, deleting $d$ as soon as every incompatible pair above $d$ has lost at least one member at an earlier stage. Starting with singleton frontiers ensures that every entry is deleted. The deletion rule is an arithmetical transfinite recursion. Testing the sets $I_d$ for directedness, downward closure and the condition of Lemma~\ref{t2} then uses only number quantifiers.

For a simple example, forbid three isolated vertices as an ordinary subgraph. Every allowed graph has at most two vertices. Over a labelled vertex the edge and the nonedge are incompatible extensions of rank zero. The singleton therefore has rank one. Thus (ii) holds, although the edge and the nonedge are also incompatible over the empty base, so (i) fails.

\subsection{Restricting and extending the tuple}

For a maximal profile on a tuple, its restriction to a subtuple is obtained by forgetting the other labels and taking downward closure. This is precisely the profile on the subtuple in any realization. Indeed, forgetting labels gives only diagrams realized on the subtuple. Conversely, any finite piece containing the subtuple can first be enlarged to include the omitted vertices.

The restriction is maximal. A finite diagram compatible with the restricted profile can be joined to the whole realization over the subtuple by the compactness argument above. In the joint graph take a finite piece containing the diagram and all the original labels. By maximality of the full profile this piece already embeds in the original realization over all labels. Restricting that embedding gives the desired diagram on the subtuple.

\begin{lemma}\label{t4}
Two maximal profiles agreeing on their common labelled subtuple can be joined on the union of their tuples, with possible further identifications between sides, preserving both profiles.
\end{lemma}

\begin{proof}
Choose realizations. Any two finite pieces containing the common labels give entries of the common restricted profile and so have a joint extension over those labels. Compactness joins the realizations. List the images of their labels without repetition, then extend the profile of this combined tuple to a maximal one in a larger graph. Neither original profile can have increased on its own tuple.
\end{proof}

For example, if the maximum degree is one and a common labelled vertex has a neighbour in each graph, the two neighbours must be identified.

\subsection{Realizing countably many extensions}\label{construction}
We will embed a graph one vertex at a time. An image for the next vertex may have all the required adjacencies to the preceding vertices and still prevent the embedding from being continued. To avoid this difficulty we first construct a host in which we can realize a prescribed countable set of extensions.

Let $\mathcal R$ be any countable collection of countable labelled members of $\K$, and let $H\in\K$. There is an extension $U$ of $H$ such that, for every $R\in\mathcal R$ and every ordered tuple $\bar u$ of distinct vertices of $U$ of the same length as the tuple of labels of $R$,
\[
 \begin{gathered}
  R\text{ and }(U,\bar u)\text{ have a joint extension}\\
  \Longrightarrow\quad R\text{ embeds in }U\text{ over }\bar u.
 \end{gathered}                                                     \tag{*}\label{extension}
\]

\begin{proof}
If $\mathcal R$ is empty take $U=H$. Otherwise partition $\N$ into countably many infinite sets. Name the vertices of $H$ from the first set and reserve one further set for each stage. List all pairs of a graph $R\in\mathcal R$ and a tuple of names of the appropriate length, repeating each pair infinitely often. When the tuple is present and the current graph can be joined to $R$ over it, take such a joint extension. Otherwise keep the current graph. Each stage may have countably many vertices. Keep the old names and use the set reserved for that stage for the new vertices.

The union $U$ belongs to $\K$, since every forbidden copy would be present at a finite stage. If $R$ can be joined to $U$ over $\bar u$, the same holds at every stage containing the tuple. The pair $(R,\bar u)$ occurs again after the tuple has appeared, so we obtain the required embedding. This proves \eqref{extension}.
\end{proof}

\subsection{The minimum number of hosts}\label{hosts}

\begin{theorem}\label{t5}
If condition (ii) of Theorem~\ref{t1} holds, then
\[
                            u(\K)=|\MM_\emp|.                        \tag{5}\label{hostsformula}
\]
For each $I\in\MM_\emp$ there is a host $U_I$ with unlabelled profile $I$ and the following property. For any finite tuple of distinct vertices of $G\in\K$ and any assignment of distinct images in $U_I$, an embedding extending that assignment exists exactly when every finite induced subgraph containing the tuple embeds over the assignment.
\end{theorem}

\begin{proof}
Choose one labelled realization of each maximal profile over each finite base, using one representative of each ordered base type. There are only countably many profiles to consider by Section~\ref{count}. Form $\mathcal R$ by forgetting the first label of each chosen realization, keeping the vertex. Keep the unlabelled realizations as they are. Starting with any $H\in\K$, construct $U$ satisfying \eqref{extension} for this collection.

We show that every assignment $\bar a\mapsto\bar u$ for which $(G,\bar a)$ and $(U,\bar u)$ admit a joint extension can be extended to an embedding. Choose such a joint extension $J$, identifying the old labels, and take a vertex $x$ of $G$ outside $\bar a$. Put its image first in the distinguished tuple of $J$. Enlarge this profile to a maximal one. Let $(R,z\bar r)$ be its chosen realization, with $z$ the new first label. Then
\[
  \prof(J,x\bar a)\subseteq\prof(R,z\bar r),\qquad
  \prof(U,\bar u)\subseteq\prof(R,\bar r),
\]
where vertices in $J$ are denoted by their original names. The second inclusion follows by forgetting the first label, since a finite piece can always be enlarged to include that vertex.

The second inclusion puts every finite piece of $(U,\bar u)$ in the profile of $(R,\bar r)$. By directedness any such piece and any finite piece of $(R,\bar r)$ have a joint extension over the old tuple. Compactness gives a joint extension of the two graphs. Apply \eqref{extension} to obtain an embedding $f$ of $(R,\bar r)$ in $(U,\bar u)$. Set $x\mapsto f(z)$. The first inclusion now gives
\[
             \prof(G,x\bar a)\subseteq\prof(U,f(z)\bar u).
\]
Thus the enlarged assignment again admits a joint extension. Enumerate $G$ and iterate. Each step preserves the preceding assignment. Every pair is eventually assigned, so the resulting injection preserves edges and nonedges. The condition on all finite induced subgraphs in the theorem is precisely inclusion of the initial profiles, which suffices by the same argument. Necessity follows by restriction.

For $I\in\MM_\emp$ take $H$ realizing $I$. Its extension $U_I$ still has unlabelled profile $I$ by maximality. Every unlabelled profile lies in some maximal one, so the hosts suffice. No host contains realizations of two distinct maximal unlabelled profiles, since its profile would extend both. This proves \eqref{hostsformula}.

Under (i) the ordered set $P_\emp$ is directed, so its only maximal ideal is $P_\emp$ itself. Hence (i) and (ii) give a universal member. The obstructions in Section~\ref{obstructions} prove necessity, completing Theorem~\ref{t1}.
\end{proof}

\section{Choosing the embeddings}\label{selectors}
Suppose $\K$ contains an infinite graph and has a universal member $U$. An embedding in $U$ can then be chosen for each $G\in\K$. How much of $G$ do we need to know in order to choose the image of its first vertex, or of its first $n$ vertices?

Take as inputs the members of $\K$ with vertex set $\N$. Give this space the topology of agreement on finite induced subgraphs and $V(U)^\N$ the product topology, with $V(U)$ discrete. A \emph{selector} assigns to each input an embedding in $U$. A function of Baire class at most one is a pointwise limit of a sequence of continuous functions.

\begin{theorem}\label{t6}
For every countable universal host there is a selector of Baire class at most one. A continuous selector exists if and only if, for every $A$, any two diagrams over $A$ have a common extension. The latter condition can be checked by a finite procedure.
\end{theorem}

\begin{proof}
Identify the vertex set of the host constructed in Theorem~\ref{t5} with $\N$. At stage $n$ choose the lexicographically least embedding of the input on $[0,n)$ and pad its sequence of images with zeros. This map to $\N^\N$ depends on only finitely many edges and is continuous. We show convergence to the lexicographically first infinite embedding.

Suppose a prefix has already stabilized to one admitting a full extension, starting with the empty prefix. Let $j$ be the least next image admitting a full extension. By Theorem~\ref{t5} each smaller candidate fails on some finite initial segment. There are only finitely many such candidates. Once these exclusions apply, the next image must be $j$. Induction gives convergence. The limit preserves every pair of vertices. For any other universal host, compose the limit and all the approximations with a fixed embedding of the constructed host into it.

The condition on diagrams is the amalgamation property. Suppose it holds. Consider an embedding of a finite induced subgraph of the input into the host constructed in Theorem~\ref{t5}. By amalgamation, any two finite pieces of the input and the host containing the matched vertices have a joint extension over those vertices. Compactness gives a joint extension of the two graphs. As we proved in Theorem~\ref{t5}, this suffices to extend the given embedding to the entire input. We may choose the first possible image of the next vertex by checking only its adjacencies to earlier vertices and avoiding their images. Each output prefix now depends only on the corresponding input prefix. As before, composition gives a continuous selector into any universal host.

For the converse, observe that we can add countably many isolated vertices to any finite $B\in\K$. Indeed, an infinite universal host contains a copy of $B$ and infinitely many vertices outside that copy. Delete all edges except those of the copy. This preserves membership in $\K$, since the forbidden graphs are excluded as ordinary subgraphs.

Now suppose the selector is continuous. Place a finite $A\in\K$ first on $\N$ and leave all other vertices isolated. By continuity, the images of the vertices of $A$ are fixed as soon as a sufficiently long finite initial segment is fixed. Given two diagrams over $A$, form two inputs by placing the additional vertices of each diagram beyond that segment and leaving all other vertices isolated. Both inputs belong to $\K$ by the preceding observation applied to the two diagrams. The selector embeds them over the same tuple in the host, proving amalgamation.

It remains to show that amalgamation can be decided by a finite test. It suffices to amalgamate pairs of one-point extensions. To see this, amalgamate an arbitrary finite extension with a single new point by adding the vertices of the finite extension one at a time. At each step the other side has at most one extra vertex over the current base. If it has already been identified, nothing is required. Then add the vertices of a second arbitrary extension one at a time using this result.

Let $x,y$ be the two new points over $A$. If they have the same neighbours in $A$, we can identify them. Otherwise they must be distinct, and if an amalgam exists we can delete the edge $xy$ without affecting either embedding. If the resulting union contains a copy of $F\in\CC$, the copy uses both points. Keep its vertices in $A$ and one vertex of $A$ distinguishing the two neighbourhoods. This leaves at most $|F|-2$ vertices of the copy in the base, and at most one more vertex. A failure is therefore witnessed on a base of size at most
\[
             \max(\{1\}\cup\{|F|:F\in\CC\})-1 .                      \tag{6}\label{basebound}
\]
Enumerate the allowed bases up to this bound, then enumerate the two neighbourhoods and check the permitted one-point extensions. If the neighbourhoods differ, test the union with $xy$ absent. A forbidden subgraph in any such union witnesses failure of amalgamation.
\end{proof}

Can one cover the input space by countably many sets and choose the embeddings continuously on each set? For classes closed under countable disjoint unions the same incompatible pair already rules this out.

\begin{proposition}\label{t7}
If the class is closed under countable disjoint union and some $P_A$ contains an incompatible pair, no selector into a fixed host is continuous on each set of a countable cover of the input space. No regularity is required of the sets in the cover.
\end{proposition}

\begin{proof}
Fix incompatible diagrams $B_0,B_1$ over $A$. We first give a continuous family of inputs indexed by $X=(\N\cup\{\infty\})^\N$, where the natural numbers are isolated and a neighbourhood of $\infty$ contains all but finitely many natural numbers. For each coordinate set aside a disjoint block of vertices, consisting of a copy of $A$ and one finite set for each $m\in\N$. Give each such set $\max(|B_0|,|B_1|)$ vertices. If the coordinate has finite value $m$, extend the copy of $A$ to a copy of $B_{m\bmod 2}$ using vertices of the $m$th set. All unused vertices are isolated. If the coordinate is $\infty$, only the copy of $A$ is used. The class contains these graphs by closure under disjoint unions. Any finite set of vertices meets only finitely many of the reserved sets. Hence its induced graph is locally constant, even at points with infinite coordinates.

For each coordinate, look at the tuple of images of its copy of $A$. Assign the bit zero if $B_0$ embeds over this tuple and one otherwise. For a finite value $m$ incompatibility forces the bit to be $m\bmod 2$. If the selector is continuous on each member of a countable cover, the inverse images of those sets cover $X$, and each bit is continuous on each inverse image.

Enumerate these inverse images. At a given step we have fixed only finitely many coordinates. To avoid the next set, take a fresh coordinate. If the set has no point with that coordinate equal to $\infty$ under the current restrictions, fix it at $\infty$. Otherwise take such a point. By relative continuity there is a basic neighbourhood of the point on which the bit is constant within the set. Fix the finitely many other coordinates defining that neighbourhood and give the fresh coordinate a sufficiently large finite value whose parity differs from the bit. This excludes the set. The restrictions are nested and fix only finitely many coordinates at each stage. Any completion of their union avoids all the sets, contradicting the assumption that they cover $X$.
\end{proof}

\section{A forbidden linear forest}\label{forests}
Komj\'ath, Mekler and Pach \cite{kmp} proved that a universal graph exists if the sole forbidden graph is a finite path. See also Cherlin, Shelah and Shi \cite[Section~9]{css} and the classification of single forbidden trees by Cherlin and Shelah \cite[Theorem~1]{subtree}. We consider a linear forest together with any number of further finite constraints. As the example of two disjoint edges in the introduction shows, a single host need no longer suffice.

\begin{theorem}\label{t8}
If some $L\in\CC$ is a linear forest (a disjoint union of finite paths, possibly including singletons), $u(\K)$ is finite and computable from $\CC$. A family of this minimum size can be given by finite descriptions, with no restriction on the other members of $\CC$.
\end{theorem}

The forbidden linear forest bounds the height of a rooted forest describing each graph in $\K$. We first obtain a finite universal family by truncating the numbers of children of each type. To find the minimum we then have to decide which of the resulting graphs embed in one another. A graph embedding need not preserve the rooted forest structure.

\subsection{Constructing the family}

If $|L|=1$, only the empty graph is allowed. Otherwise put $h=|L|-1\ge1$ and $m=\max_{F\in\CC}|F|$. The path on $h+1$ vertices contains $L$ after edge deletions. Thus no member of $\K$ contains a path on $h+1$ vertices. We use the usual rooted forest description of graphs of bounded tree-depth \cite[pp.~115--144]{sparsity}. Every member admits a spanning rooted forest of height at most $h$ (counting vertices) such that edges run between ancestors and descendants. Indeed, in a connected component choose a root. In each remaining component choose a neighbour of the root as its own root and recurse. Each line of descent gives a simple path, so this procedure stops after at most $h$ levels, even in an infinite component. Colour each vertex at level $j$ by $j-1$ bits recording adjacency to its ancestors in order. These data determine the graph. Vertices in distinct branches are nonadjacent, and for comparable vertices the lower vertex supplies the relevant bit.

We call the following finite descriptions \emph{templates}. Starting at level $h$ and going upwards, a type specifies its colour and, for every available child type one level down, a multiplicity in
\[
                       0,1,\ldots,m-1,\infty .
\]
Use the same multiplicities at an artificial root at level zero. Interpret $\infty$ as countably many identical copies, and omit the artificial vertex from the graph. There are only finitely many resulting descriptions and we can enumerate them. Every input forest maps into its template by truncating counts of equal child types at $m$, recording all counts at least $m$ as $\infty$. The map preserves and reflects ancestry and preserves levels and colours. It therefore induces a graph embedding.

Conversely, every selection of at most $m$ vertices in the template lifts to its originating forest with the same induced graph. To see this, temporarily add the ancestors of the chosen vertices. At each node at most $m$ children of any type have been used. Match them injectively and recurse. Thus passing to a template cannot create a forbidden copy. For any candidate template $S$, let $S[b]$ replace each infinite multiplicity by $b$. We can test whether $S$ belongs to $\K$ by testing $S[m]$. Indeed, a forbidden copy in $S$ would use at most $m$ children at each node, so it could be renumbered into $S[m]$. Conversely $S[m]$ is induced in $S$.

It follows that the templates $S$ for which $S[m]\in\K$ form a finite universal family. If all the forbidden graphs are connected, the disjoint union of these templates is allowed and embeds in one of them. Thus in this case one template suffices. For arbitrary $\CC$ we still have to determine how many we need.
\subsection{Comparing two templates}\label{compare}

Replace a finite multiplicity by that many separate slots, and use one slot for an infinite multiplicity. To specify a vertex, follow the slots from the artificial root to that vertex, giving also a natural number at each infinite slot to specify which copy is used. We call this the \emph{address} of the vertex, and the sequence of slots alone its \emph{shape}. Copies are numbered independently at each parent. For two templates $S,T$ of height at most $h$, let $a$ be the number of vertices of $S[2h]$ and $t$ the number of shapes of $T$. By the finite Ramsey theorem \cite{ramsey}, choose $b$ so that any colouring of $2h$-subsets of $[0,b)$ in at most
\[
                        (1+t)^a(h+1)^{\binom a2}
\]
colours has a homogeneous set of size $5h$. Such a $b$ can be found by finite search. We claim, writing $\hookrightarrow$ for induced graph embedding,
\[
                 S\hookrightarrow T
          \quad\Longleftrightarrow\quad
                 S[b]\hookrightarrow T[\max(1,|S[b]|)].              \tag{7}\label{ramseytest}
\]
For the forward implication restrict the embedding to $S[b]$. At each infinite slot of each parent in $T$, at most $|S[b]|$ copies are used by the image. Renumbering these copies gives the desired embedding. Conversely, regard the finite embedding as taking values in $T$. Record for each vertex the target shape, and for each pair the length of the common prefix of the two target addresses, counting whole slots with their indices.

Each $2h$-subset of the index set specifies a copy of $S[2h]$ by using those numbers, in order, at every infinite slot. Use this record as the colour of the $2h$-subset. There are at most $t$ choices for each target shape and $h+1$ for each common prefix length, so the bound on the number of colours suffices. Take a homogeneous set of size $5h$. The addresses of any one or two vertices of $S$ use at most $2h$ distinct indices. Replace these, in increasing order, by the first indices of the homogeneous set and read the record on its first $2h$ indices. This assigns a target shape to each vertex and a common prefix length to each pair.

We need consistency for triples since agreement of prefixes of a fixed length has to be transitive. For a set of at most three vertices, replace its distinct indices in increasing order by the first indices of the homogeneous set. This uses at most $3h$ positions. For each pair in this set, supplement its used positions to a $2h$-set with elements after position $3h$. There are $2h$ such elements. The indices of the pair come first in this $2h$-set and are in the same relative order as before. By homogeneity we recover the same record for the pair. The same argument applies to a single vertex. Consequently for each such set all the data are realized simultaneously in $T$, with the correct adjacencies. The renumbering preserves the adjacencies in $S$, since it preserves equality of indices at each level.

We can now choose actual addresses in $T$. For each depth $j$, on vertices whose target shape reaches that depth, put two distinct vertices in the same class if their common prefix has length at least $j$. These are equivalence relations by the argument for triples, and the partitions refine one another as the depth increases. At each parent, every child class has a well-defined next slot. Distinct child classes cannot demand the same single slot, since the two representatives would have to agree for one more slot. At an infinite slot assign distinct natural numbers to the child classes demanding it. Recursion gives all required addresses. The records for pairs ensure that distinct vertices have distinct addresses. Their shapes and the length of their common prefix determine adjacency. This proves \eqref{ramseytest}.

\begin{proof}[Conclusion of the proof of Theorem~\ref{t8}]
By \eqref{ramseytest} we can compare every pair of retained templates. Identify mutually embeddable templates, order the resulting classes by embeddability and keep one representative of each maximal class. Every retained template embeds in one of the representatives. If a host contains a maximal representative, the host itself embeds in a retained template. By maximality that template belongs to the same equivalence class as the representative. Hence one host cannot contain representatives of two different maximal classes. Thus the number of representatives is the least possible.
\end{proof}

\section{Examples}\label{examples}
We have seen that forbidding $2K_2$ gives $u(\K)=2$. The next three examples give $1$, $\aleph_0$ and $2^{\aleph_0}$, respectively. All three are obtained by restricting vertex degrees. The cases of maximum degree two and three are also discussed in \cite[Introduction]{gu}.

\subsection{Maximum degree two}
For $\CC=\{K_{1,3}\}$ the components are paths and cycles, with isolated vertices, rays and two-way infinite paths allowed. Every finite path and every ray embeds as a segment of a two-way infinite path. Thus countably many copies of each finite cycle and of the two-way infinite path suffice. A triangle and a four-cycle with one labelled vertex each are incompatible. Both images would have to be the component of the same labelled vertex, since each vertex on a cycle already has two neighbours. Thus one host suffices, but by Proposition~\ref{t7} no selector is continuous on each member of a countable cover.

\subsection{At most one vertex of degree three}\label{onevertex}
Now allow one vertex of degree three and keep the bound of two at all other vertices. To express this by a finite list, forbid $K_{1,4}$ and all unions of two three-leaf stars with different centres, allowing every possible overlap. Removing the exceptional vertex from its component leaves at most three connected graphs of maximum degree two, with at most three marked neighbours altogether. There are countably many such pointed isomorphism types. Take the disjoint union of the preceding host and each possible exceptional component in turn, also allowing no exceptional component. This gives a countable family.

Conversely, for each $n\ge3$ attach one leaf to an $n$-cycle. In any host the attachment point must land on the unique vertex of degree three. Two distinct cycles through it would have to diverge or rejoin at another vertex of degree at least three. Thus one host can cover at most one of these lengths, giving $u(\K)=\aleph_0$.

\subsection{Maximum degree three}
For $\CC=\{K_{1,4}\}$ we exhibit a splitting tree. Use a chain of finite blocks with two degree-two ports and all remaining degrees three. Delete one edge from each of $K_4$ and $K_{3,3}$ to obtain the two block types. The endpoints of the deleted edge serve as ports. Both blocks are bridgeless. Join consecutive blocks by one bridge from exit to entry. Start with a fixed one-port cap, a $K_4$ with one edge subdivided, and use its new vertex as the exit. Label this vertex and take it as the base $A$. Choose one of the two block types for a zero and the other for a one.

In an infinite chain every vertex has degree three. Its image in a graph of maximum degree three is therefore a whole component. The component containing the labelled vertex determines all bits by removing its bridges and reading the successive block sizes from the cap. This gives the lower bound in \eqref{continuum} directly. For the finite diagrams in \eqref{split}, take the cap alone for the empty word and append a block for each bit, leaving the last exit open.

Each joining edge stays a bridge. Every vertex on the side containing the cap already has degree three, so no return path can be added. The final block has room for only one further incident edge, at its exit. Such an edge would itself be a bridge. Thus deleting bridges recovers the successive block sizes starting at the labelled vertex of the cap in any extension. Two different next blocks are incompatible, proving \eqref{split}.

\section{The number of hosts}\label{packing}
\subsection{Finite families of incompatible graphs}
We can express the cardinality in Theorem~\ref{t5} in terms of finite graphs alone. Call a family of pairwise incompatible finite members of $\K$ a \emph{packing}.

For $n\in\N$, write $W_n(\CC)$ if there exists a packing of size $n$. The graphs in a packing may have different orders. Write $S(\CC)$ for the existence of a splitting tree \eqref{split} over some base. In this section we also allow the empty class, with minimum zero, $W_0$ true and no splitting.

\begin{theorem}\label{t9}
For every finite list of finite graphs and every $k\in\N$,
\[
  u(\K)\le k \quad\Longleftrightarrow\quad
  \neg S(\CC)\ \land\ \neg W_{k+1}(\CC).                         \tag{8}\label{threshold}
\]
In particular, if there is no splitting, $u(\K)$ is the supremum of the finite packing sizes, and this supremum is $\aleph_0$ if the sizes are unbounded.
\end{theorem}

\begin{proof}
We show that $W_n$ is equivalent to the existence of at least $n$ distinct maximal ideals of $P_\emp$. Extend the profile of each member of a packing to a maximal ideal. Directedness prevents any two of the resulting ideals from being equal.

Conversely, fix distinct $I_1,\ldots,I_n\in\MM_\emp$. For each ordered pair $i\ne j$ choose $d_{ij}\in I_i\setminus I_j$, which exists by maximality. By Lemma~\ref{t2} choose $e_{ji}\in I_j$ with $d_{ij}\conf e_{ji}$. In each $I_i$ take a common upper bound $B_i$ of all the finitely many diagrams chosen in it. For $n=1$ take any $B_1\in I_1$. Then $B_i\conf B_j$ whenever $i\ne j$, since a joint extension would join $d_{ij}$ and $e_{ji}$. This gives the required packing.

When $S(\CC)$ fails, the set of maximal ideals of $P_\emp$ is at most countable and Theorem~\ref{t5} gives its cardinality as $u(\K)$. This proves both assertions in the absence of splitting. When $S(\CC)$ holds, \eqref{continuum} rules out every finite bound. For the empty class the assertions follow directly.
\end{proof}

Given $n$ finite graphs, the bound in Section~\ref{diagrams} allows us to check whether they witness $W_n$. It gives no bound on the orders of the graphs we have to try. Even for a fixed $k$, \eqref{threshold} involves an additional well-foundedness test. For $k\ge1$ the exact tests are
\[
\begin{aligned}
 u(\K)=k &\iff \neg S(\CC)\land W_k(\CC)\land\neg W_{k+1}(\CC),\\
 u(\K)=\aleph_0 &\iff \neg S(\CC)\land (\forall n)\,W_n(\CC),\\
 u(\K)=2^{\aleph_0} &\iff S(\CC).
\end{aligned}
\]
In the middle line the packings for different $n$ need not be nested.

\subsection{Prescribing the minimum}\label{transfers}
We reduce the existence of a single universal graph to the problem of deciding whether the minimum is a given positive integer or $\aleph_0$. Take $\CC$ to be a finite list of finite connected graphs. Here a connected graph is nonempty. The class $\K$ is closed under countable disjoint unions, so its minimum is either $1$ or $2^{\aleph_0}$ by Theorem~\ref{t1} and \eqref{continuum}. For the construction we need a member of the list. If the list is empty we first replace it by $\{K_3\}$, since both the class of all countable graphs \cite{rado} and that of triangle-free graphs \cite{henson} have a universal graph.

\begin{theorem}\label{t10}
For each $m\in\{1,2,\ldots,\aleph_0\}$ one can effectively produce a finite list of finite graphs defining a class $\K_m$ with
\[
  u(\K_m)=
  \begin{cases}
    m & \text{if }u(\K)=1,\\
    2^{\aleph_0} & \text{if }u(\K)=2^{\aleph_0}.
  \end{cases}                                                       \tag{9}\label{transfer}
\]
Moreover, in both cases the supremum of the sizes of finite packings in $\K_m$ is $m$.
\end{theorem}

\begin{proof}[Proof for finite $m$]
Choose $F\in\CC$ and $r\ge\max(4,|F|)$. Then $K_r$ is excluded from $\K$. For $1\le i\le m$, form $H_i$ by attaching two paths of lengths $i$ and $2m-i$ edges at a common vertex of $K_r$, using fresh vertices elsewhere. Each has a unique $r$-clique. All have order $b=r+2m$ and the same number of edges, but their unordered pairs of arm lengths differ. Hence no $H_i$ is an ordinary subgraph of another.

Define $\K_m$ by two requirements. Each connected component must belong to $\K$ or be an ordinary subgraph of some $H_i$. In the whole graph there may be at most one $r$-clique, counted by vertex sets.

These requirements can be expressed by finitely many forbidden subgraphs. First forbid the unions of two $r$-cliques with distinct vertex sets, taking all possible overlaps. Set $d=\max(\{b+1\}\cup\{|A|:A\in\CC\})$. Also forbid each connected graph of order at most $d$ failing the component condition. A violating component contains a connected forbidden $A\in\CC$. If $|A|>b$, the copy of $A$ itself witnesses the failure. Otherwise, when the component has more than $b$ vertices, enlarge the copy inside the component one adjacent vertex at a time to order $b+1$. If it has at most $b$ vertices, use the whole component. This proves sufficiency. Necessity follows by closure of the component condition under taking connected subgraphs.

The graphs $H_i$ are pairwise incompatible in $\K_m$. Every copy must occupy the entire component containing it, since this component contains an $r$-clique and must fit inside some $H_j$. Two distinct choices would require two $r$-cliques. A connected ordinary subgraph of $H_i$ containing an $r$-clique has to retain the entire clique and initial segments of the two arms. It therefore embeds \emph{inducedly} into $H_i$. Assign each finite graph in $\K_m$ to an index $i$ for which its component containing the $r$-clique embeds in $H_i$. If it has no $r$-clique, choose any index. For two graphs assigned to the same $i$, take one copy of $H_i$ together with the disjoint union of all the $K_r$-free components of both graphs. This is a joint host in $\K_m$. Thus the maximum packing size is exactly $m$.

If $U$ is universal for $\K$, take one host for each $i$ consisting of the disjoint union of $U$, one $H_i$ and countably many copies of every connected $K_r$-free subgraph of the $H_j$. These cover $\K_m$. In the reverse direction, from each host in a universal family for $\K_m$ delete the components outside $\K$ and adjoin countably many copies of every finite connected member of $\K$. The result belongs to $\K$. This operation takes a cover of $\K_m$ to a cover of $\K$, because the deleted components have size at most $b$ and any finite source components can be placed in the added copies. Thus any universal family for $\K_m$ has at least $u(\K)$ members. Together with the packing of size $m$ and the general upper bound $2^{\aleph_0}$, this proves \eqref{transfer} for finite $m$.
\end{proof}

\begin{proof}[Proof for $m=\aleph_0$]
Keep $r$ as above. Define $\mathcal B$ by allowing arbitrary components of order at most $r$. In all larger components together require maximum degree at most three and at most one vertex of degree three. This class has a finite presentation. Forbid all connected graphs of order $r+1$ with a vertex of degree at least four. Also forbid every union, with possible overlaps, of two connected graphs of order $r+1$ carrying distinct designated centres of degree at least three. In a larger component any offending star can be enlarged to order $r+1$ while remaining connected.

By the path and cycle argument in Section~\ref{onevertex} there are only countably many possible connected components up to isomorphism. There is a countable cover of $\mathcal B$, obtained by choosing the exceptional large component, if any, and adding countably many copies of each permitted component of order at most $r$ and each larger component of maximum degree at most two.

Take $\K_{\aleph_0}=\K\cup\mathcal B$. This union has a finite presentation. Forbid all unions of one exclusion from each list, identifying vertices across the two graphs in every possible way while keeping each copy injective. Additional edges are irrelevant. A graph violates both lists exactly when it contains such a union.

For $n>r$ use the disjoint union of $K_r$ and an $n$-cycle with a single leaf attached. These graphs belong to $\mathcal B$ and lie outside $\K$. A common host for two different lengths would have to belong to $\mathcal B$. Both attachment points would have to map to the only vertex of degree three among the components of order greater than $r$. This would put that vertex on two cycles of different lengths, which is impossible by Section~\ref{onevertex}. This gives unbounded finite packings. If $\K$ has a universal member, adding it to the countable cover of $\mathcal B$ proves the desired equality.

Suppose now that $u(\K)=2^{\aleph_0}$. We claim $\K\not\subseteq\mathcal B$. Otherwise the connected members of $\K$ would have only countably many isomorphism types, and countably many copies of each would give a single universal graph by disjoint union. Fix $X\in\K\setminus\mathcal B$. For each $G\in\K$, the disjoint union $G\sqcup X$ belongs to $\K$ and cannot embed into any member of $\mathcal B$. Hence the members of $\K$ in any cover of $\K\cup\mathcal B$ already cover $\K$. This gives the lower bound $2^{\aleph_0}$ and completes the proof of Theorem~\ref{t10}.
\end{proof}

\section{The decision problem}\label{decision}
We use natural number codes for finite lists of finite graphs and computable many-one reductions. We write $\Pi^1_1$ and $\Sigma^1_1$ for the effective classes. A set of natural numbers is $\Pi^1_1$ if and only if membership of $n$ can be expressed as well-foundedness of a tree $T_n\subseteq\N^{<\N}$, with membership in $T_n$ computable uniformly in $n$. The tree representation is given in \cite[Lemma~2.2]{gu}. Conversely, well-foundedness says that every infinite sequence has an initial segment outside the tree. The complements of these sets form $\Sigma^1_1$. See also Sacks \cite{sacks}.

For each fixed positive integer $k$ the conditions $u(\K)=k$ and $u(\K)\le k$ belong to $\Pi^1_1$. The same holds for finiteness, countability and equality to $\aleph_0$. Indeed, all the conditions on finite packings in Section~\ref{packing} are arithmetical, including boundedness of the packing sizes, and the absence of a splitting tree is $\Pi^1_1$. Equality to $2^{\aleph_0}$ is $\Sigma^1_1$.

Gu \cite[Theorems~1.2 and~1.3]{gu} proved the completeness result for connected constraints. We ask how much the shape of the forbidden graphs can be restricted in the reduction. A graph has \emph{neighbourhood diversity} at most $d$ if we can partition its vertices into at most $d$ parts, each a clique or an independent set, with either all or none of the possible edges between any two parts \cite[Definition~2]{lampis}.

\begin{theorem}\label{t11}
For any fixed $s\ge 1$, the existence of a universal member is $\Pi^1_1$-complete even for finite lists of finite connected graphs each containing $K_s$ and having diameter at most six and neighbourhood diversity at most $40$. All parts of the partition can be required to be cliques, so the independence number is also at most $40$.
\end{theorem}

We prove Theorem~\ref{t11} in Section~\ref{diversity}. We first give its consequence for the number of hosts and then prove a version with a bound on the radius. Theorem~\ref{t11A} uses Gu's machine directly, whereas the proof of Theorem~\ref{t11} requires a bound on the number of registers.
\begin{corollary}
For every fixed integer $k\ge1$, each of the five conditions
\[
 u(\K)=k,\quad u(\K)\le k,\quad u(\K)<\aleph_0,\quad
 u(\K)\le\aleph_0,\quad u(\K)=\aleph_0
\]
is $\Pi^1_1$-complete and hence undecidable. The condition $u(\K)=2^{\aleph_0}$ is $\Sigma^1_1$-complete. For equality to $k$ or $\aleph_0$ the lower bound holds even if the supremum of the finite packing sizes is specified in advance to be $k$ or $\aleph_0$, respectively.
\end{corollary}

\begin{proof}
Apply \eqref{transfer} to the instances of Theorem~\ref{t11}. Use $m=k$ for the first two conditions, $m=1$ for finiteness and countability, and $m=\aleph_0$ for the last condition. The continuum case is the complement of countability by Theorem~\ref{t9} and \eqref{continuum}.
\end{proof}

\subsection{A bound on the radius}\label{radius}
A graph is \emph{weakly universal} for $\K$ if it belongs to $\K$ and contains every member of $\K$ as an ordinary subgraph. We use the reduction of Gu \cite[Theorem~1.3]{gu} in the form implemented in \cite{gulean}. Two details of the construction are relevant here. The code of the program can be made large without changing the tree it tests, and the image of a vertex within distance three of every other vertex retains this property when vertices are identified.

\begin{thma}\label{t11A}
Fix $s\ge 1$. For any $\Pi^1_1$ set $A\subseteq\N$ there is a primitive recursive map $n\mapsto\CC_n$ to finite lists of finite connected graphs, each containing $K_s$ and having radius at most three, hence diameter at most six. For the corresponding classes $\K_n$,
\[
   n\in A\ \Longleftrightarrow\ u(\K_n)=1,\qquad
   n\notin A\ \Longleftrightarrow\ u(\K_n)=2^{\aleph_0}.
\]
In the second case there is no countable graph in $\K_n$ containing all members even as ordinary subgraphs. The existence of a strongly universal member is $\Pi^1_1$-complete under this restriction.
\end{thma}

\begin{proof}
Choose uniformly computable trees $T_n$ such that $n\in A$ if and only if $T_n$ is well founded. In Gu's construction a program deciding membership in a tree gives a counter machine. For a well-founded tree the resulting class has a strongly universal member. If the tree has an infinite branch, even weak universality fails. We check the clique order and the distances in the forbidden graphs.

Choose a fixed program which, on a pair $(b,x)$, tests membership of the sequence coded by $x$ in $T_{\max(b-s,0)}$. Specialize its first input to $n+s$. In the program coding used in \cite{gulean} each successor in a constant increases the code, and a composition or pair has larger code than either argument. Thus the specialized code $e$ is at least $s$ and is primitive recursive in $n$. The specialized program tests $T_n$, since $(n+s)-s=n$. The tree-testing subroutine begins with a chain of $e$ increment instructions. For a machine with $R$ registers and $L$ instructions, the order of the cliques used in the encoding is
\[
                  q=10(R+3+L+1)^2+2\ge L\ge e\ge s .
\]

In this encoding an instance of an instruction is called a \emph{fact}. Its arguments, including the two times involved, are represented by vertices outside a $q$-clique. The numbers of neighbours they have in the clique specify the instruction and the order of its arguments. Section~\ref{coding} describes the encoding for six registers.

Each forbidden graph is obtained from a diagram by identifying vertices without collapsing any edge. The diagrams fall into four cases. In each we exhibit a $q$-clique and a vertex at distance at most three from all the vertices.
\begin{enumerate}[label=(\roman*),leftmargin=2em]
\item For two intersecting cliques take a shared vertex. For two cliques joined by an edge take an endpoint of that edge.
\item For one clique with additional incident edges take any vertex of the clique.
\item For two exterior vertices joined by an edge take either endpoint. If they have a common neighbour, take that neighbour. Each exterior vertex is at distance at most two from every vertex of the clique to which it is joined.
\item In a diagram recording two facts take any argument they share. Each argument is adjacent to a vertex of its own clique. The shared argument therefore reaches either clique in at most two steps and every other argument in at most three.
\end{enumerate}

In a surjective edge-preserving image in a simple graph, the $q$ vertices of a clique have distinct images. Also the image of the chosen vertex still reaches every vertex in at most three steps. Thus every forbidden graph is connected, contains $K_s$ and has radius at most three. The passage from $e$ to the list of forbidden graphs is primitive recursive \cite{gulean}. In the case of an infinite branch there can be no strongly universal member. Since the forbidden graphs are connected, condition (i) of Theorem~\ref{t1} holds, so \eqref{continuum} gives $u(\K_n)=2^{\aleph_0}$. Section~\ref{order} gives the upper bound.

For undecidability alone, use the tree consisting of the empty sequence and those strings $0^d$ for which a given program has not halted on input zero within $d$ steps. The only possible infinite branch is the constant zero sequence. The tree is well founded exactly when the program halts. A decision procedure on the stated graph families would decide halting.
\end{proof}

\section{A bound on neighbourhood diversity}\label{diversity}
We now prove Theorem~\ref{t11}. The number of instructions needed to decide membership in a recursive tree depends on the tree. We shall keep the number of registers fixed. A transition can then be specified by a bounded number of arguments, which will give the required bound on the number of parts of each forbidden graph.

We use the construction of Gu \cite[Sections~3 and~4]{gu} with six registers and one further restriction on the neighbours of the cliques used to represent transitions. We give the details, as the bound has to hold for every forbidden graph produced by the reduction.

\subsection{The machine}
By the recursive tree normal form \cite[Lemma~2.2]{gu}, it suffices to transform a decision procedure for a tree $D\subseteq\N^{<\N}$ into a finite list with the stated bounds for which a universal member exists if and only if $D$ is well founded.

The six registers have disjoint domains of values. Each domain consists of countably many copies of each of the successor systems $\N$, $\mathbb Z$ and $\mathbb Z/l\mathbb Z$ for $l\ge2$. A zero is a point without predecessor. An instruction specifies the old and new states and one of four operations. It increments one register, decrements one with a predecessor, tests one for zero or leaves all the registers unchanged. Instructions with identical effects may have different names. An infinite run gives an infinite word by reading the names of its instructions in order. Let $W$ be the set of these words, allowing \emph{all} initial configurations.

A round proceeds as in the proof of \cite[Theorem~1.3]{gu}. At the entry state clear the five auxiliary registers by decrementing to zero, then transfer the main register $A$ to an auxiliary and back. If this procedure terminates, all six values lie on copies of $\N$. Otherwise a decrement loop runs forever. After clearing the registers and restoring $A$, the machine chooses at each step whether to increment $V$ and repeat, or to leave the loop. On leaving with $V=v$, replace the value $a$ of $A$ by
\[
                            2^v(2a+1).
\]
With zero as the code of the empty string, this operation appends the digit $v$. The exponent of two recovers $v$. If the odd part is $w$, the previous code is $a=(w-1)/2$. Since $a<2^v(2a+1)$, repeated decoding reaches zero, so every initial natural number codes a finite string. Run a deterministic decider for membership of the resulting string in $D$, preserving the new code. On rejection the machine stops. On acceptance choose between two differently named instructions, both of which return to the entry state without changing the registers. We call the choice the return bit.

To check that six registers suffice, denote them by $A,V,L,R,B,T$. To double $A$, decrement it to zero, adding two to $T$ for each decrement, and transfer $T$ back to $A$. Double $A$ once and increment it to obtain $2a+1$. Then double it once for each decrement of $V$ until $V$ is zero. Copy $A$ to $B$ using $T$ to restore $A$. The registers $L$ and $R$ store the portions of the tape to the left and right of the scanned symbol as stacks. The finite control stores the scanned symbol. To give the decider its input in unary, push one copy of the input symbol onto $R$ for each decrement of $B$ until $B$ reaches zero. Pop the first symbol into the finite control.

Represent the tape symbols, including the blank, by distinct positive digits in a fixed base larger than any of them. A push multiplies the stack value by this base and adds the new digit. A pop divides by the base and returns the remainder. Both operations use $T$ for the transfer, keeping remainders in the control. An empty stack supplies a blank. Each non-choice state has a single instruction, no instruction, or a zero test paired with a decrement. The zero test and the decrement cannot both apply at the same value. Changing the decider therefore changes only the finite control and the list of instructions.

If $D$ has a branch, start with all registers zero and choose the successive values of $v$ along the branch. All rounds then accept and the return bits can be chosen arbitrarily, giving $2^{\aleph_0}$ different words. If $D$ is well founded, infinitely many completed rounds are impossible. The successive accepted strings would extend one another by one digit, and their union would be a branch, even for a nonzero initial code. An arbitrary run may start inside a subroutine. Even so, there are only finitely many return bits and exits from the increment loop, since between any two exits the machine must pass through the entry state. The word is determined by the initial configuration, the positions of the exits and the positions and values of the return bits. There are only countably many choices of these data. Hence $W$ is countable exactly in the well-founded case.

\subsection{Representing the transitions by relations}

All the relational structures considered here are countable. Following Gu \cite[Proposition~4.1]{gu}, we use one relation for each instruction. An instance of a relation, which we call a \emph{fact}, specifies two distinct times, the six source values and, for an increment or decrement, the changed value. The arguments of a fact are distinct. The instruction determines the endpoint states and carries unchanged values forward. For a change from $x$ to $y$, declare $x\to y$ for an increment and $y\to x$ for a decrement. A zero test marks the tested value. Time and register sorts must be disjoint, configurations at a common time must agree, and at most one fact can leave a given time. In each register the indicated successor pairs must form an injective partial function with no predecessor of a tested zero. Each violation is witnessed by two facts sharing an argument. Enumerate every identification between two tuples respecting within-tuple distinctness and keep exactly the violations.

We claim that the resulting class of structures has a universal member under fact-preserving injections if and only if $W$ is countable. Indeed, each run yields a structure on fresh successive times. In any host the image of the initial time determines the entire word, since there is at most one outgoing fact at each time. This gives the necessity.

Conversely, put each component of the partial successors into a fresh matching value system. Paths with a first value start at zero, and paths without one embed into $\mathbb Z$. Cycles use their matching length. Use distinct copies for distinct components. All zero tests are respected. This turns the facts into genuine transitions.

If $W$ is countable, there are only countably many runs, since each is determined by its initial configuration and its word. For each configuration take countably many single times with that configuration. Also take countably many copies of each realizable directed cycle of length at least two and of each infinite run. Use disjoint sets of times for the copies, allowing their register values to be shared. For each valid transition into an existing time add countably many new predecessor times realizing that transition. Repeat this construction countably often and add countably many unused elements.

To embed a given structure, consider a component of its time graph. The forward orbits of adjacent times meet, and hence so do those of any two times in the component, since outdegree is at most one. Following outgoing edges from any time, we either reach a sink, enter a cycle or trace a forward ray. Place this sink, cycle or ray in a fresh copy. All other vertices reach it in finitely many steps and can be placed in order of distance, using the reserved predecessors. Send the elements occurring in no facts into the unused set. This proves universality even for incomplete sets of facts.

\subsection{Representing a fact by a clique}\label{coding}

We use the weights in the construction of \cite[Theorem~3.1]{gu}, taking the following value of $N$. Let $\ell$ be the number of instructions. Put $N=10(10+\ell+s)^2$ and $q=N+2$. For relation $j$, $1\le j\le\ell$, the arity $a$ is $8$ or $9$. Assign the successive arguments the weights
\[
  1,2,\ldots,a-2,\quad a-1+j,\quad
  N-\sum_{i=1}^{a-2}i-(a-1+j).
\]
The weights increase strictly. Their number gives $a$, the penultimate weight gives $j$, and their order identifies the arguments. They sum to $N$. We shall represent each argument by a vertex outside a $q$-clique, joined to as many vertices of the clique as its weight specifies. Since a fact has at most nine arguments, we can impose the additional requirement that a $q$-clique have at most nine distinct exterior neighbours.

Distinct $q$-cliques must be disjoint with no edges between them. Each vertex of a $q$-clique has at most one neighbour outside that clique, and at most $N$ edges leave the clique. Write $Z$ for all exterior neighbours of these cliques. The set $Z$ must be independent and every vertex must have at most one neighbour in $Z$. No vertex of $Z$ is in a coding clique. On $Z$ read a fact whenever the positive numbers of neighbours in a clique have a prescribed weight list, in the order of the arguments. Require the decoded facts to satisfy the preceding rules.

Every injective edge-preserving map between allowed graphs sends exterior neighbours to exterior neighbours and preserves facts. Indeed, a clique representing a fact already has $N$ edges leaving it. Injectivity keeps their exterior ends outside the image clique. There is no room for another edge to leave the image clique, so all weights stay the same \cite[Lemma~3.2]{gu}.

\subsection{The universal graph for the encoding}

Given a permitted relational structure $Y$, we construct a graph $J(Y)$ which decodes to $Y$, following \cite[Lemma~3.4]{gu}. Begin with the underlying set of $Y$ as an independent set. For every function $d:Y\to\N$ of support at most nine and sum at most $N$, take infinitely many separate $q$-cliques joining $d(y)$ distinct vertices to $y$, with disjoint choices for distinct $y$. Omit a function precisely when its positive values encode a fact absent from $Y$. Taking $d(y)=1$ and all other weights zero ensures that every $y\in Y$ occurs as an exterior neighbour.

Add a countable graph coloured by $Y\cup\{\bot\}$ universal under colour-preserving induced embeddings subject to excluding $K_q$ and monochromatic $K_{q-1}$ of a colour in $Y$. The finite coloured graphs satisfying these conditions admit free amalgamation, since every clique in a free amalgam lies on one side. There are countably many isomorphism types, so the usual Fra{\"{\i}}ss{\'e} construction applies \cite{fraisse,hodges}. Join each vertex of colour $y\in Y$ to $y$ alone in $Y$, and give this graph no edges to the added cliques. A $q$-clique meeting an added clique but leaving it would require an exterior vertex with $q-1>N$ neighbours there. All other unintended cliques are excluded by the colour conditions. The graph therefore meets all the rules.

Now suppose the structure decoded from an allowed graph $G$ admits a fact-preserving injection into $Y$. For each $q$-clique of $G$ transfer its exterior counts to the images of the corresponding vertices of $Z$, setting all remaining counts to zero. A function obtained this way cannot have been omitted, since the injection preserves facts. Send the cliques to separate copies with those counts. Within each clique match the vertices according to their exterior neighbour, matching the remaining vertices arbitrarily. The vertices of $G$ outside both $Z$ and the coding cliques have no clique neighbours and at most one neighbour in $Z$. If such a vertex has a neighbour $z\in Z$, give it the colour of the image of $z$ in $Y$. Otherwise give it colour $\bot$. These vertices induce no $K_q$, and a monochromatic $K_{q-1}$ of a colour in $Y$ would form a $K_q$ together with the common neighbour in $Z$. We can therefore embed this remaining graph in the coloured graph, preserving colours. The maps together give an induced embedding of $G$ into $J(Y)$.

Thus a universal relational structure gives a strongly universal graph. Conversely a weakly universal graph, by decoding embeddings of every $J(Y)$, would yield a universal relational structure.

\subsection{The forbidden graphs}\label{witnesses}

We list only the edges needed to witness the violations in \cite[Lemma~3.2]{gu}, including here the extra restriction on the number of exterior neighbours. Each listed configuration is forbidden as an ordinary subgraph. For the last case this uses the fact that a clique representing a fact already has the full $N$ edges leaving it. We count the parts of a partition witnessing neighbourhood diversity as we go.

\begin{enumerate}[label=(\roman*),leftmargin=2em,itemsep=4pt]
\item Two distinct overlapping $q$-cliques, or two disjoint ones linked by an edge. In the first case partition into intersection and differences, and in the second isolate the endpoints of the edge as singleton parts.
\item One clique with two edges leaving the same vertex, or ten distinct exterior neighbours with one incident edge each, or $N+1$ edges leaving different vertices with at most nine distinct exterior ends. In the first two cases give each exterior vertex and each incident clique vertex its own part and put the rest of the clique in one part. In the last case give each exterior vertex its own part and group the clique vertices by their exterior neighbour, keeping those with none in a separate part. At most $21$ parts are needed.
\item Two distinct exterior neighbours adjacent or at distance two, each with a witnessing edge to a clique. It suffices to consider graphs passing the preceding rules. The two cliques can coincide. A middle vertex of the path cannot belong to a clique, since that would give two exterior edges at one vertex. Use singleton parts for the at most three outside vertices and the at most two clique vertices on witnessing edges. The rest of each clique forms one part.
\item Two facts witnessing a violation of the rules on transitions. Use their two disjoint coding cliques, the argument vertices and the prescribed edges. One clique cannot code two distinct facts. The tuples share an argument, so at most $17$ vertices are exterior. Give these singleton parts and partition each clique into at most ten parts by exterior neighbour or absence thereof. This gives at most $17+2\cdot 10=37$ parts.
\end{enumerate}

In particular, the bound of $40$ holds. Every part is a clique and between any two parts either all or none of the possible edges are present. All witnesses are connected and contain $K_q$. In (i) and (ii) diameter is at most three. In (iii) two steps suffice to reach the relevant exterior neighbour from its clique, with at most two further steps between the neighbours. In (iv) every vertex is at distance at most three from a shared argument. Thus diameter is at most six throughout.

We can enumerate all overlaps, endpoints and identifications of the two tuples. Each graph on the list has at most $2q+17$ vertices. Conversely every violation contains a listed witness by the case analysis. Combining the two translations, the constructed class has a strongly universal member exactly when $W$ is countable, equivalently when $D$ is well founded. The upper bound on complexity was proved in Section~\ref{order}. This proves Theorem~\ref{t11}.\qed

\section{Infinite forbidden graphs}\label{infinite}

The finiteness of each forbidden graph matters. For example, forbidding $K_{\aleph_0}$ leaves every finite diagram available. Nevertheless there is no universal member, by a folklore argument recorded by Komj\'ath and Shelah \cite[Introduction]{ks}. If $U$ were universal, adjoining a new vertex adjacent to all of $U$ would give another allowed graph. Embedding it into $U$ gives a self-embedding $f$ of $U$ and a vertex $v$ outside its range adjacent to the whole range. Then $v,f(v),f^2(v),\ldots$ form an infinite clique.

In the proof of Theorem~\ref{t1} we used the fact that the union of an increasing sequence of allowed graphs is allowed. The example explains why we need an additional condition if a forbidden graph can be infinite. We use the ordinal tests of Gu \cite[Lemma~7.1 and Theorem~7.2]{gu}. In the formulation below, the labels in the proof of necessity are the orbits of finite tuples under automorphisms of a universal graph.

Let $\CC$ now be a finite family of arbitrary graphs. Discard the uncountable members, which cannot occur in a countable graph, and assume as before that the empty graph is allowed. A \emph{chart} is a finite simple graph on $[0,n)$ together with a natural-number label on every ordered tuple of distinct vertices, including the empty tuple. Different lengths may use the same numbers. A chart embedding preserves all these labels and is induced on the graph. Consider a collection $\mathcal D$ of charts, closed under isomorphisms and restrictions with renumbering, with just one empty chart. Require amalgamation for chart embeddings, allowing identifications. In particular any two charts embed into a third over the empty chart.

\begin{theorem}\label{t12}
The class of countable $\CC$-free graphs has a universal member exactly when some such collection $\mathcal D$ satisfies the following conditions.
\begin{enumerate}[label=(\alph*),leftmargin=2em,itemsep=2pt]
\item No chart contains a finite forbidden subgraph. For each countably infinite forbidden $F$ with a fixed enumeration, the tree of charts on $[0,n)$ whose graphs contain all edges of $F$ on the first $n$ vertices, ordered by initial restriction, has no infinite branch.
\item Every allowed finite graph has a chart. For every countable ordinal $\alpha$ the test below has no infinite branch.
\end{enumerate}
\end{theorem}

\subsection{The test for a countable ordinal}\label{ordinal}
A labelling of a countable graph is \emph{coherent} if each finite induced labelled subgraph belongs to $\mathcal D$ after renumbering. Fix a countable ordinal $\alpha$. We describe a tree of finite attempts to construct an infinite allowed graph admitting no coherent labelling. As we specify the graph on successive initial segments of $\N$, we also assign ordinals below $\alpha$ to nodes of the following trees, with the ordinals decreasing strictly from parent to child.
\begin{enumerate}[nosep,leftmargin=2em,midpenalty=10000]
\item The tree of charts whose graphs equal the successive initial segments of the growing graph.
\item For each countably infinite forbidden graph, the tree of injective edge-preserving maps from its initial segments into the growing graph, ordered by restriction.
\end{enumerate}
Discard an attempt as soon as the graph contains a finite forbidden subgraph or a required inequality fails. At stage $s$ use the graph on $[0,s)$ and process all candidate search nodes with code at most $s$ whose required vertices are present, including their ancestors. Use fixed injective natural-number codes. Preserve earlier decisions, and assign ranks only to actual nodes. Order the finite attempts by initial restriction.

\subsection{Proof of Theorem~\ref{t12}}

For a fixed infinite graph on $\N$, a branch in the chart search is a coherent labelling of the entire graph, and a branch in a forbidden-map search is an ordinary copy. A countable tree without an infinite branch admits a decreasing rank into a countable ordinal by well-founded recursion. Consequently the ordinal tests in (b) exclude precisely the possibility of an infinite allowed graph without a coherent labelling. Indeed, such a graph admits simultaneous ranks into a common countable ordinal, obtained by taking a countable supremum and adding one. Conversely, an infinite branch of attempts supplies all the ranks, since every candidate node is eventually processed. The decreasing ranks preclude both a coherent labelling and a copy of an infinite forbidden graph. A finite forbidden copy would have stopped the construction at a finite stage. This interpretation uses no effectiveness assumption on the infinite forbidden graphs.

\lead{Necessity}Given a universal member $U$, label each finite tuple of distinct vertices by a number coding its orbit under the automorphism group of $U$. Use the finite induced labelled subgraphs as charts. For amalgamation, realize both charts in $U$. The two copies of the common tuple have the same orbit label, so an automorphism aligns them. Taking the induced union gives an amalgam. Every allowed graph inherits a coherent labelling from an embedding in $U$, proving (b).

Any coherent chain of charts can be realized in $U$ by induction. At each step align the previous finite tuple by an automorphism and use the new chart. A forbidden infinite branch in (a) would therefore give a forbidden ordinary copy in $U$.

\lead{Sufficiency}Use the usual amalgamation construction \cite{fraisse,hodges}, in the form of \cite[Lemma~2.1]{gu}. Starting with the empty chart, build a chain of charts meeting all finite extension requests. Each request specifies a chart embedding $A\to B$ and a copy of $A$ in the chain so far. Amalgamation realizes $B$ over that copy at a later stage. There are countably many charts and finite maps. Number the vertices as they appear and schedule each possible request infinitely often, ignoring those that are not yet applicable. If the orders are bounded, the union may itself be finite. Every finite restriction of the union is a chart, so (a) excludes every forbidden graph. By (b) each allowed graph has a coherent labelling. Embed it successively into the union using the extension property. Forgetting the labels gives the required induced embedding.\qed

Theorem~\ref{t12} gives no decision procedure, since the criterion quantifies over a collection of charts and all countable ordinals.

If both the inputs and the host must be countably infinite, omit the requirement in (b) that every allowed finite graph have a chart. Gu \cite[Proposition~7.3(ii)]{gu} makes the corresponding omission for his labelled criterion when some forbidden graph is countably infinite and every forbidden graph has an edge. In our formulation we also require charts of arbitrarily large order. This is necessary since an infinite host has finite restrictions of every order. Conversely, the extension property over the empty chart places all these charts in the union, forcing it to be infinite.

\clearpage
\section*{Formal verification}
In Lean, \lc{UP0533.end\_to\_end} combines the criterion in Theorem~\ref{t1} with the complexity and undecidability results of Theorem~\ref{t11A}. The statement uses ordinary subgraphs for forbidden copies and induced embeddings for universality. The negative case for weak universality is included in \lc{UP0533.gap\_reduction}. Theorems~\ref{t5} and~\ref{t9} on the number of hosts are proved in \lc{FiniteDiagrams.theorem5} and \lc{FiniteDiagrams.Thresholds.threshold}.

We use Gu's formalization \cite{gulean} of the tree and machine constructions. For the upper bound we use his computable tree. Its well-foundedness is equivalent to that of the order in Section~\ref{order}, since both characterize universality. Both conventions for countability are covered. For infinite forbidden graphs the Lean proof uses Gu's labelled criterion \cite[Theorem~7.2]{gu}.

The proofs in Sections~\ref{selectors}--\ref{examples}, the construction in Theorem~\ref{t10}, the bound on neighbourhood diversity in Theorem~\ref{t11} and the proof of Theorem~\ref{t12} by tuple orbits are outside the formalization. The \href{https://zenodo.org/records/25368537}{accompanying files on Zenodo} give the sources, the versions of Lean and Mathlib and instructions for checking the proofs.

\subsection*{Use of AI tools}
The research, the programs and a draft of this paper were developed with the assistance of AI models. The main AI contributions to the proof came from GPT-6.3~Astra. The author is responsible for the content.


\begin{thebibliography}{99}
\setlength{\itemsep}{2pt}

\bibitem{subtree}
G.~Cherlin and S.~Shelah, \href{https://arxiv.org/abs/math/0512218}{Universal graphs with a forbidden subtree}, \emph{J. Combin. Theory Ser.~B} \textbf{97} (2007), 293--333.

\bibitem{block}
G.~Cherlin and S.~Shelah, \href{https://sites.math.rutgers.edu/~cherlin/Preprint/BlockPathv2.pdf}{Universal graphs with a forbidden block path}, version~2, August 2014.

\bibitem{css}
G.~Cherlin, S.~Shelah and N.~Shi, \href{https://arxiv.org/abs/math/9809202}{Universal graphs with forbidden subgraphs and algebraic closure}, \emph{Adv. Appl. Math.} \textbf{22} (1999), 454--491.

\bibitem{fraisse}
R.~Fra{\"{\i}}ss{\'e}, \href{https://doi.org/10.24033/asens.1027}{Sur l'extension aux relations de quelques propri\'et\'es des ordres}, \emph{Ann. Sci. \'Ecole Norm. Sup.} (3) \textbf{71} (1954), 363--388.

\bibitem{gu}
Qiyuan (Alex) Gu, \href{\gurepo/blob/\gucommit/cfree-universality/paper/cfree-universal.pdf}{Universal graphs with forbidden subgraphs and the decision problem of Cherlin and Shelah}, preprint, Zenodo, 2026, \textup{doi:10.5281/zenodo.25230309}.

\bibitem{gulean}
Qiyuan (Alex) Gu, \href{\gurepo/tree/\gucommit/cfree-universality/lean}{Universal $\CC$-free graphs}, Lean~4 formalization, GitHub, revision \texttt{f12e980c1fd8}, 2026.

\bibitem{henson}
C.~W. Henson, \href{https://doi.org/10.2140/pjm.1971.38.69}{A family of countable homogeneous graphs}, \emph{Pacific J. Math.} \textbf{38} (1971), 69--83.

\bibitem{hodges}
W.~Hodges, \href{https://doi.org/10.1017/CBO9780511551574}{\emph{Model Theory}}, Cambridge University Press, Cambridge, 1993, Chapter~7.

\bibitem{kmp}
P.~Komj\'ath, A.~H. Mekler and J.~Pach, \href{https://doi.org/10.1007/BF02787220}{Some universal graphs}, \emph{Israel J. Math.} \textbf{64} (1988), 158--168.

\bibitem{kp}
P.~Komj\'ath and J.~Pach, \href{https://doi.org/10.1007/BF01305955}{The complexity of a class of infinite graphs}, \emph{Combinatorica} \textbf{14} (1994), 121--125.

\bibitem{ks}
P.~Komj\'ath and S.~Shelah, \href{https://arxiv.org/abs/math/9308221}{Universal graphs without large cliques}, \emph{J. Combin. Theory Ser.~B} \textbf{63} (1995), 125--135.

\bibitem{lampis}
M.~Lampis, \href{https://arxiv.org/abs/0910.0582}{Algorithmic meta-theorems for graphs of bounded vertex cover}, arXiv:0910.0582, 2009.

\bibitem{sparsity}
J.~Ne\v{s}et\v{r}il and P.~Ossona de Mendez, \href{https://doi.org/10.1007/978-3-642-27875-4_6}{Bounded height trees and tree-depth}, in \emph{Sparsity}, Springer, Berlin, 2012, 115--144.

\bibitem{rado}
R.~Rado, \href{https://doi.org/10.4064/aa-9-4-331-340}{Universal graphs and universal functions}, \emph{Acta Arith.} \textbf{9} (1964), 331--340.

\bibitem{ramsey}
F.~P. Ramsey, \href{https://www.cs.umd.edu/~gasarch/BLOGPAPERS/ramseyorig.pdf}{On a problem of formal logic}, \emph{Proc. London Math. Soc.} (2) \textbf{30} (1930), 264--286.

\bibitem{sacks}
G.~E. Sacks, \href{https://doi.org/10.1017/9781316717301}{\emph{Higher Recursion Theory}}, Springer, Berlin, 1990. Reprinted by Cambridge University Press, Cambridge, 2017.

\end{thebibliography}
\end{document}